\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.73in,hcentering]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ph}{\varphi}
\title[A quadratic bound for squared totients]{The first two exceptions to a quadratic bound\\ for sums of squared totients}
\author{Sunidhi Ashtekar}
\author{Sarvesh Kapre}
\date{December 2026}
\begin{document}
\begin{abstract}
Let $a(n)$ be the least positive $m$ for which $m+n$ divides
$\ph(m)^2+\ph(n)^2$, whenever such an $m$ exists. We find
$a(482254)=249278581071$, which exceeds $482254^2$ by about $7.18\%$.
This is the first exception after $33$ to the quadratic bound proposed
by Sun in OEIS A248035. We give a witness for every earlier input and
two ways to check the large prime factors in the minimum calculation.
\end{abstract}
\maketitle

\section{The bound and the exact value}
Write $\ph$ for Euler's totient function. For a positive integer $n$,
call a positive integer $m$ a witness if
\begin{equation}\label{test}
                  m+n\mid\ph(m)^2+\ph(n)^2 .
\end{equation}
Sun \cite{oeis} proposed that every $n$ has a witness and that, except at
$n=33$, its least witness $a(n)$ is at most $n^2$. His table runs through
$n=10000$. We disprove the bound. The existence question remains open.

\begin{theorem}[Computer-assisted]\label{main}
For $1\le n\le N=482254$, the minimum $a(n)$ exists and exceeds
$n^2$ exactly when $n=33$ or $n=N$. The two exceptions are
\[
\begin{array}{r@{\qquad}r@{\qquad}r@{\qquad}r}
\toprule
 n & n^2 & a(n) & a(n)-n^2\\
\midrule
 33 & 1089 & 1523 & 434\\
 482254 & 232568920516 & 249278581071 & 16709660555\\
\bottomrule
\end{array}
\]
\end{theorem}

Set $M=249278581071$. The short part of the certificate is
\begin{align*}
 N&=2\cdot241127, &\ph(N)&=241126,\\
 M&=3^2\cdot13\cdot23\cdot127\cdot729403, &\ph(M)&=145576968768 .
\end{align*}
Thus $\ph(M)^2+\ph(N)^2=85015779316\,(M+N)$. This lowers
the upper bound $7657568896948$ in our \href{https://github.com/sunidhiashtekar/discoveries/blob/fe8d859ce24c670a9591838067c333c03128a7e9/manuscripts/squared-totients/bound.pdf}{earlier version}.

\section{Earlier inputs}
For each $1\le n<N$ the supplement gives one witness. To verify the
tables we require consecutive indices starting at $1$ and ending at
$482253$, recompute both totients by trial division and test
\eqref{test}. For each of the $482252$ inputs other than $33$ we
also check $1\le m\le n^2$. At $33$ we compute each totient directly
by counting coprime residues for $1\le m\le1523$. Only $1523$
passes. No minimality claim for any other earlier row is needed.

\newpage
\section{A search by prime factors}
We now take $n=N$ and partition $1\le m\le M$ at $B=500000$.
Since $B^2>M$, an integer in the second row of the table below
has exactly one prime factor above $B$, occurring just once.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Case & Integers tested & Witnesses\\
\midrule
All prime factors at most $B$ & $80759581758$ & $0$\\
A prime factor above $B$ & $168518999313$ & $1$\\
\midrule
Total & $249278581071$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Small prime factors}
Begin with $(m,h)=(1,1)$ and test it. Append prime factors in
nondecreasing order, using a sieve of primes up to $B$. For each
allowed next prime $p$ with $mp\le M$, test the pair
\[
       (mp,h')\qquad\text{where}\quad
       h'=\begin{cases}
          hp & \text{if $p$ repeats the last factor},\\
          h(p-1) & \text{otherwise}.
       \end{cases}
\]
The invariant $h=\ph(m)$ follows by the prime-power formula.
Every admissible factorization is reached once, since deleting its last
prime recovers its unique predecessor. The pair for $mp$ needs
further expansion only if $mp^2\le M$, as the next factor is at least
$p$. Testing the pair precedes this pruning step.

\subsection*{One large prime factor}
Here $m=tq$ with $q>B$ prime. Consequently
\[
         t\le T=\left\lfloor M/(B+1)\right\rfloor=498556<B<q .
\]
A segmented sieve generates each such prime $q\le M$. For every
$1\le t\le\lfloor M/q\rfloor$, test \eqref{test} with
$\ph(tq)=\ph(t)(q-1)$. We obtain $\ph(t)$ by applying Euler's
product formula to a table through $T$. Each pair occurs once, and
the only witness is $(t,q)=(341757,729403)$. This finishes the proof
of Theorem~\ref{main}.

\subsection*{Checking the enumeration}
Let $\pi(x)$ count primes up to $x$ and $P(x)$ denote their sum. The
second row has size and sum of inputs given respectively by
\[
 \sum_{t=1}^T\bigl(\pi(M/t)-\pi(B)\bigr),\qquad
 \sum_{t=1}^T t\bigl(P(M/t)-P(B)\bigr).
\]
We computed both by a separate sieve over the distinct values of
$\lfloor M/i\rfloor$. Subtraction from $M$ and $M(M+1)/2$ gives the
corresponding figures for the first row. Both counts and both sums
agreed with the traversals, with sums compared modulo $2^{64}$.
These comparisons check bookkeeping. Completeness follows from
the two enumerations above.

\subsection*{Exact remainders}
Put $h=\ph(m)$, $d=m+N$ and $y=h^2+\ph(N)^2$. Then $h<2^{38}$,
$d<2^{39}$ and $y<2^{77}$. The first traversal forms $y$ in 128 bits
and writes $y=2^{24}u+v$ with $0\le v<2^{24}$. It replaces $y$ by
$2^{24}(u\bmod d)+v<2^{63}$ before the final division. In the second,
write $h=2^{19}r+s$ with $0\le s<2^{19}$. The congruent numerator
\[
             2^{19}(rh\bmod d)+sh+\ph(N)^2
\]
fits in 64 bits, as do the products $rh$ and $sh$.

\newpage
\section{A divisor test and independent checks}
We can replace the second traversal by fewer than half a million
factorizations. The following test also works outside the search range.

\begin{lemma}\label{reduction}
Write $m=tq$ with $q$ prime and $q\nmid t$. Put
$g=\gcd(n,t)$, $a=n/g$ and $b=t/g$. If $m$ is a witness for $n$, then
\[
       d=bq+a\mid C=(b\ph(n))^2+\bigl(\ph(t)(a+b)\bigr)^2.
\]
The divisibility remains true after removing from $C$ every prime
power supported on a prime divisor of $b$.
\end{lemma}
\begin{proof}
We have $m+n=gd$, $\ph(m)=\ph(t)(q-1)$ and
$b(q-1)\equiv-(a+b)\pmod d$. Multiply the numerator of
\eqref{test} by $b^2$ and reduce modulo $d$. Finally,
$\gcd(d,b)=\gcd(a,b)=1$.
\end{proof}

For example, no prime can be a witness for $N$, even without a size
bound. At $t=1$ we get $C=290711632901$, prime by trial division.
Since $d=N+q>1$, we would have $d=C$ and hence
$q=89\cdot3266417423$.

\subsection*{Applying the lemma}
For $n=N$ and each $1\le t\le T$, repeatedly divide $C$ by
$\gcd(C,b)$ until the gcd is one. Factor the remaining integer,
check primality and the product, then enumerate all its positive
divisors $d\le\lfloor(M+N)/g\rfloor$. Retain $d>a$ with
$b\mid d-a$, $q=(d-a)/b$ prime and $q\nmid t$. Retest
\eqref{test} with the full modulus $tq+N$, since the lemma gives
only a necessary condition. Allowing even $q\le B$ at this step
introduces harmless overlap. The $8958393$ divisors gave eight
candidate pairs and again only the witness $M$.

\subsection*{The final interval}
As a further check we independently sieved $\ph(m)$ in consecutive
blocks over $N^2<m\le M$. For each prime up to $\sqrt M$ we removed
its powers from the multiples in a block and applied its totient
factor once. Any residual cofactor above one is prime. Direct unsigned
128-bit division of each numerator by $m+N$ again gave only $M$.

\subsection*{Reproduction and formal scope}
Run \texttt{python3 reproduce.py -{}-full} with a C++17 compiler
supporting unsigned 128-bit integers. Add \texttt{-{}-flint} for
the divisor check with python-flint 0.9.0. Lean verifies the witness,
Lemma~\ref{reduction} and the implication from the two exclusions to
minimality. The exhaustive computations remain outside Lean.

\subsection*{Contributions}
Both authors contributed equally to planning, discussion and prompting.
OpenAI Codex developed the arguments, programs and manuscript.

\end{document}